\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.13in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor}
\definecolor{ink}{HTML}{143856}
\definecolor{accent}{HTML}{006C69}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
pdftitle={A two-pool adversary for online budgeted allocation}]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\ALG}{\mathrm{ALG}}
\newcommand{\Rev}{\mathrm{Rev}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\pplus}[1]{\left(#1\right)_+}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} A two-pool adversary for online\\[4pt] budgeted allocation\par}
\vspace{9pt}
{\small Research manuscript \quad $\cdot$ \quad 27 December 2026}
\end{center}

\begin{abstract}
We give an oblivious input distribution proving a randomized competitive
ratio upper bound strictly below $0.631373$ for online budgeted allocation
with truncated payments. Budgets are one and each item has a common
positive bid on its eligible set. A pair of complementary bids first
targets a group and then a hidden subset. We remove one advertiser
from the subset and run separate random-deletion processes on the two
resulting populations. This preserves a difference in residual budgets
that pooling would erase. We derive the exact limiting value of the
distribution under explicit inequalities, including the probability that
a small group contains no untouched advertiser. For the main example
the limit lies between $0.63137291$ and $0.63137293$. A finite instance
with $12{,}500$ advertisers gives a bound below $0.63147$.
\end{abstract}

\section{Model and result}

There are $N$ advertisers of budget one. Items arrive sequentially with
nonnegative bids. An algorithm may discard an item or irrevocably assign
it to one advertiser. A bid $v$ at residual budget $r$ earns
$\min(v,r)$ and reduces the budget by the same amount.
The benchmark $\OPT$ is the maximum revenue of an integral offline
allocation. The input is fixed independently of the algorithm's random
bits. We study the worst-case ratio of expected revenue to $\OPT$.

\begin{theorem}\label{th:main}
Every randomized online algorithm has competitive ratio strictly below
$0.631373$, even when the positive bids lie in
$\{0.46089,0.53911,0.68532,1\}$ and all positive bids on each
item are equal. With only the three positive bids $\{1/2,3/4,1\}$,
the ratio is strictly below $0.631506$.
\end{theorem}

The shrinking eligible sets of Karp, Vazirani, and Vazirani~\cite{kvv}
give the classical $1-1/e$ obstruction. The small-bid regime was studied
by Mehta et al.~\cite{msvv}. For general bids, Panigrahi and Zhang
\cite{pz} showed that the randomized ratio is strictly smaller than
$1-1/e$. Their middle stage uses a unit bid and two half bids per group,
with a random choice between two halves, one deletion in each half,
and a common final pool. Correia~\cite{cor} obtained a bound below
$0.631896$ with that structure and a three-slope potential.

We retain the initial and final random-deletion processes. The middle
stage here has just two items, one deletion and a freely chosen size
of the hidden subset. Two different price functions will account for
the two final pools. We also give an online policy attaining the limiting
bound against this particular distribution. This distinguishes the
value of the distribution from the still unknown worst-case optimum.

\section{The input distribution}\label{sec:model}

Fix integers $m>b\ge2$ and parameters
\[
 0<a<x\le\tfrac12,\qquad y=1-x,\qquad
 0<\alpha<1,\qquad h=\log(1/\alpha).
\]
Assume $M=\alpha N$ is integral and divisible by $m$. All limiting
statements take $N$ through such multiples, for fixed rational $\alpha$.
Use the abbreviations
\[
 q=b/m,\qquad \lambda=1-1/b,\qquad
 u=1-q,\qquad w=q\lambda=(b-1)/m .
\]
An active advertiser can be eligible even if its residual budget is zero.
Deletion concerns future eligibility alone.

\paragraph{Prefix.}
Start with all advertisers active. While more than $M$ are active,
issue one item of bid $1-a$ on the entire active set and then delete a
uniformly random active advertiser.

\paragraph{Pairs.}
Partition the $M$ survivors uniformly at random into groups of $m$.
In each group $G$ issue an item of bid $x$ on $G$, followed by an item
of bid $y$ on a uniform $b$-subset $T\subset G$. This subset is hidden
until the second item. Delete one uniformly random member of $T$ after
the second decision. The subset draws are independent across groups,
and each deletion is uniform conditional on its subset. Put the members
of $G\setminus T$ into pool $U$ and the survivors of $T$ into pool $V$.

\paragraph{Tails.}
Process $U$ and $V$ separately, in that order. In each pool issue a
unit bid on every active member of the pool, delete a uniformly random
active member, and repeat until the pool is empty. There is one item
per step. The initial pool sizes are $uM$ and $wM$.

All other bids are zero and zero payments count as discards. All draws
can be sampled in advance. Even disclosing the partition at the start
of the pairs and both pool memberships at the start of the tails is
allowed in the upper bound. An offline allocator sends each prefix and
tail item to the advertiser about to be deleted, and both items of each
pair to the corresponding deletion in $T$. Since $x+y=1$, this collects
the largest bid on every item. Thus on every realization
\begin{equation}\label{eq:opt}
 \OPT=N\omega,\qquad \omega=1-a(1-\alpha).
\end{equation}

\section{Prices and the value formula}

For a residual budget $r$, call level $t$ present if $0<t\le r$.
The fraction of a population with level $t$ present will be called its
profile at $t$. To calculate reference profiles, start each member of
a group independently with budget $a$ with probability $h$ and budget
one otherwise. Assume $0<h<1$. A full-budget member is called fresh.

Use the following policy on each pair. The first item goes to a fresh
member if one exists, otherwise to a member of budget $a$. If the first
recipient was fresh and belongs to $T$, send the second item to it as
well. In all other cases use a fresh member of $T$ if possible, otherwise
a member of budget $a$. Such a fallback exists since $b\ge2$.
Fix any consistent order for breaking ties.

The expected profiles $Q_U,Q_V$ are constant on the following
successive intervals, open on the left and closed on the right.
\begin{equation}\label{eq:profiles}
\begin{array}{c@{\quad}c@{\quad}ccc}
\toprule
 i&\text{endpoints}& \text{first}&\text{second}&\text{third}\\
\midrule
 U&(0,a,y,1)&1-h^m/m&1-h&1-h-(1-h^m)/m\\[2pt]
 V&(0,a,x,1)&1-1/m-h^b/b&1-h-(1-h^m)/m&1-h-(1-h^b)/b\\
\bottomrule
\end{array}
\end{equation}

To see this for $U$, only the first recipient can lose budget, and it
is outside $T$ with probability $u$. Its payment is $x$ with probability
$1-h^m$ and $a$ otherwise, independently of this membership.
For $V$, compute the profile in $T$ before deletion, since uniform
deletion preserves the mean. A fresh first recipient in $T$ spends
one in total with probability $q(1-h^m)$. This accounts for the
loss on $(a,x]$. On $(x,1]$ one fresh member incurs a loss whenever
$T$ has a fresh member, an event of probability $1-h^b$.
On $(0,a]$ the expected count lost is
\[
 q(1-h^m)+q h^m+h^b=q+h^b .
\]
The three terms count a completed pair, a first fallback in $T$, and
a second fallback. In the last two events the charges may occur in
the same group but fall on different members.

Define prices, their cumulative functions, and the price before a
group is split by
\begin{equation}\label{eq:prices}
 p_i(t)=e^{-Q_i(t)},\qquad W_i(r)=\int_0^r p_i(t)\dd t,\qquad
 P(r)=u W_U(r)+w W_V(r).
\end{equation}
Both $W_i$ are convex, since the profiles are nonincreasing.
The coefficient of $W_V$ incorporates the survival probability $\lambda$.
The reference expected payment of a pair is
\begin{equation}\label{eq:paid}
 B_*=1-(x-a)h^m-(y-a)h^b .
\end{equation}

We use five net gains. A net gain is the current payment less the
decrease of the relevant continuation price. For the first item, the
two gains correspond to a fresh member and a member with budget $a$.
For the second, the third option completes the first payment.
\begin{align}
 A&=x-P(1)+P(y), & B&=a-P(a),\notag\\
 C&=y-\lambda(W_V(1)-W_V(x)),&
 D&=a-\lambda W_V(a),\qquad
 E=y-\lambda W_V(y). \label{eq:gains}
\end{align}
In particular $E\ge C$ by convexity. Define
\begin{align}
 d_1&=1-2a-P(1)+2P(a),\notag\\
 d_2&=C-D,\qquad d_3=A-B+q(E-C),\label{eq:slacks}\\
 \eta&=d_3h^{m-1}+q d_2h^{b-1}.\notag
\end{align}
The term $q(E-C)$ accounts for the chance to complete a pair.
Comparing $A$ and $B$ alone would give a different decision.

\begin{theorem}[Value of the distribution]\label{th:value}
Suppose $0<h<1$ and
\begin{equation}\label{eq:cond}
 d_2\ge0,\qquad d_3\ge0,\qquad d_1\ge\eta .
\end{equation}
Let $R_N$ be the supremum of $\E[\ALG]/(N\omega)$ over all online
policies for this input distribution. Then
\begin{equation}\label{eq:rho}
 \lim_{N\to\infty}R_N=\rho
 =1-\frac{\alpha}{\omega}
 \left(P(1)+\frac{(x-a)h^m+(y-a)h^b}{m}\right).
\end{equation}
For each admissible $N$ we have $R_N\le\rho+K/(N\omega)$, where
\begin{align}
 K={}&2-W_U(1)-W_V(1)+(1-\alpha)(P(1)-P(a))\notag\\
 &\quad +m d_3 h^{m-1}+bq d_2 h^{b-1} .\label{eq:finite}
\end{align}
\end{theorem}

The value of separating the pools can be seen directly in the tail
payoff. At a fixed level the limiting reward per advertiser is
$f(z)=1-e^{-z}$ when the initial fraction is $z$, as proved next.
Since $f$ is strictly concave, pooling the two populations increases
this payoff whenever their profiles differ. Keeping them separate
therefore lowers the continuation value for a given profile pair.

\section{A random-deletion tail}\label{sec:tail}

\begin{lemma}\label{lem:tail}
Start a unit-bid tail with $L$ members of residual budgets $r_j\in[0,1]$.
For any measurable price $p(t)\in(0,1]$ with
$W(r)=\int_0^r p(t)\dd t$ the expected revenue is at most
\begin{equation}\label{eq:tail}
 \sum_{j=1}^L W(r_j)+L\int_0^1 (1-p+p\log p)\dd t +1-W(1).
\end{equation}
For a fixed finite set of possible residuals, if the initial profiles
converge in probability to $Q$ at each level, serving a member of
largest residual budget each time earns limiting expected revenue per
member $\int_0^1(1-e^{-Q(t)})\dd t$.
\end{lemma}

\begin{proof}
With $s$ active members, add $(L/s)\sum W(r_j)$ to revenue so far.
A deletion preserves this extra term in expectation when $s>1$,
by uniform sampling. Dropping it at the last deletion cannot increase
the potential. An assignment of a unit bid empties its recipient and
increases the potential by at most
$\int_0^1\pplus{1-Lp(t)/s}\dd t$. For $0<p\le1$,
\[
 \sum_{s=1}^L\pplus{1-Lp/s}
 \le L\int_0^1\pplus{1-p/z}\dd z +1-p
 =L(1-p+p\log p)+1-p .
\]
This follows from the difference between the right and left sums of
an increasing function extended by zero at the origin. Integration
over $t$ proves \eqref{eq:tail}.

For attainment fix $t$ and follow the fraction of active members with
level $t$ present. Under the largest-residual policy each step removes
that level from one member as long as it is present anywhere.
At $s$ active members this decreases the fraction by $1/s$ before
deletion. The deletion adds a martingale difference of magnitude at
most $1/(s-1)$ for $s>1$. Up to $s\ge\epsilon L$ the maximal absolute
partial sum is $o_{\Prob}(1)$ by the $L^2$ maximal inequality, since
the sum of squared bounds is $O(1/(\epsilon L))$.
Before exhaustion the fraction thus equals
\[
 Q(t)-\sum_{j=s+1}^L 1/j +o_{\Prob}(1)
 =Q(t)+\log(s/L)+o_{\Prob}(1)
\]
uniformly on this range, including the first state at exhaustion.
The fraction stays zero thereafter. Taking $\epsilon<e^{-1}$ and
bracketing the zero of the displayed expression shows that the
fraction of steps collecting this level tends to $1-e^{-Q(t)}$.
For $Q(t)=0$, the initial count already bounds this fraction by
$o_{\Prob}(1)$. Sum over the finitely many level intervals and use
boundedness to pass to expectations.
\end{proof}

\section{Upper bound for all online policies}\label{sec:upper}

We prove the finite part of Theorem~\ref{th:value}. Fix the algorithm's
random tape. At the end of the pairs use $W_U$ and $W_V$ for the
surviving budgets. At the end of the prefix use $P$ for each survivor.
All conditional expectations below allow the policy to use the entire
revealed history.

\subsection{The cost of saving fresh advertisers}

During the prefix, with $s$ active advertisers, add $(M/s)\sum P(r_j)$
to the revenue. Uniform deletion preserves this term in expectation.
A payment to a fresh advertiser increases the potential by
\[
 1-a-(M/s)\big(P(1)-P(a)\big).
\]
The only residuals are $1,a,0$, since $1-a>a$. The advantage of
using a fresh advertiser over using budget $a$ is
$(1-M/s)(1-2a)+(M/s)d_1\ge (M/s)d_1$.
A payment from budget $a$ has nonnegative net gain, so the same
penalty applies to discards and zero payments.

Let $F_s$ indicate assignment to a fresh advertiser at that step and set
\[
 H=\sum_{s=M+1}^N\frac1s,\qquad
 \delta=\sum_{s=M+1}^N\frac{1-\E F_s}{s}.
\]
Let $Z$ be the number of nonfresh survivors of the prefix.
The nonfresh fraction increases by $F_s/s$ before deletion and is
preserved in expectation by deletion. Thus $\E Z/M=H-\delta$.
Writing $\Rev_1$ for prefix revenue, telescoping yields
\begin{align}
 \E\left[\Rev_1+\sum_{j\ {\rm surviving}}P(r_j)\right]
 &\le (N-M)(1-a)+M\big[P(1)-h(P(1)-P(a))\big]\notag\\
 &\quad +(1-\alpha)(P(1)-P(a))-M d_1\delta .\label{eq:prefix}
\end{align}
Here the initial potential is $MP(1)$ and
$0\le h-H\le1/M-1/N=(1-\alpha)/M$, by integral comparison.

\subsection{One hidden subset}

In a group let $L_G$ and $L_T$ denote the indicators that $G$ and $T$,
respectively, contain no fresh member \emph{before} the first decision.
Let $\Delta$ be the pair revenue plus the sum of pool prices after
deletion minus the starting sum of $P$ in the group. We claim
\begin{equation}\label{eq:pair}
 \E\Delta\le A+C+q(E-C)-d_3\E L_G-d_2\E L_T .
\end{equation}

Indeed, a member outside $T$ has continuation price $W_U$. For a
member inside $T$ it is $\lambda W_V$ before the uniform deletion.
Before revealing $T$ the expected price of an unchanged residual $r$
is precisely $P(r)$. Thus the first assignment has expected net gain
$A$ if fresh and at most $B$ otherwise. This accounts for the first
payment even if its recipient later receives the second item, by
telescoping the two changes at the realized pool price.

Let $F$ indicate a fresh first assignment. Its recipient lies in $T$
with probability $q$ conditional on the first decision when $F=1$.
On that event the second item can complete the pair with gain $E$.
In all other cases it can earn at most $C$, or at most $D$ when
$L_T=1$. The completion event and $L_T=1$ are disjoint.
These bounds use $E\ge C\ge D\ge0$. Consequently the total expected
gain is at most
\[
 B+C +\E F\big(A-B+q(E-C)\big)-d_2\E L_T .
\]
Apply $F\le1-L_G$ and $d_3\ge0$ to obtain \eqref{eq:pair}.
For the reference experiment of Section~3 with the stated policy all
inequalities are equalities. Its net gain is
\begin{equation}\label{eq:star}
 \Delta_*=A+C+q(E-C)-d_3h^m-d_2h^b .
\end{equation}

\subsection{Accounting for empty groups}

Conditionally on the prefix, each group and each hidden subset is a
uniform sample from the $M$ survivors, of size $j=m$ or $b$.
For either sample the probability $\pi_j$ of no fresh member satisfies
\[
 \pi_j
 \ge \E\left[\left(\frac{(Z-j+1)_+}{M}\right)^j\right]
 \ge h^j-jh^{j-1}(\delta+j/M).
\]
The first bound follows by exposing draws without replacement.
For the second, apply the tangent line of $z^j$ at $h$ on the
nonnegative axis, use $\E Z/M=H-\delta$ and $h-H\le1/M$.
The expectation here averages over the prefix, without conditioning
on the outcomes of earlier pairs.

Summing \eqref{eq:pair} over the $M/m$ groups now gives
\begin{equation}\label{eq:middle}
 \sum_G\E\Delta
 \le (M/m)\Delta_*+M\eta\delta
       +m d_3 h^{m-1}+bq d_2 h^{b-1}.
\end{equation}
The prefix penalty in \eqref{eq:prefix} absorbs $M\eta\delta$ by
\eqref{eq:cond}. In particular a policy cannot profit in this bound by
skipping prefix payments to reduce the frequency of empty groups.

\subsection{Combining the three stages}

Use $u_U=u$, $u_V=w$. The reference experiment gives the identity
\begin{equation}\label{eq:identity}
 P(1)-h(P(1)-P(a))+\frac{\Delta_*}{m}
 =\frac{B_*}{m}+\sum_{i=U,V} u_i\int_0^1 Q_i(t)p_i(t)\dd t .
\end{equation}
The first two terms on the left are the expected starting price per
member. Adding the expected net gain leaves the payment and the
surviving prices. The latter are the integrals on the right, since
a level contributes its price exactly when present.

Combine \eqref{eq:prefix}, \eqref{eq:middle} and the tail bound
\eqref{eq:tail} for each pool. The price sums at both stage boundaries
cancel. Inserting \eqref{eq:identity} and using $\log p_i=-Q_i$ gives
\[
 \E\ALG\le (N-M)(1-a)+M B_*/m+
 M\sum_{i=U,V}u_i\int_0^1(1-p_i(t))\dd t+K.
\]
Since $u+w=1-1/m$, this is $N\omega\rho+K$.
Averaging over the private tape proves the finite bound for randomized
policies as well.

\section{Attainment on the distribution}\label{sec:attain}

In the prefix use a fresh advertiser if one exists. If none exists,
discard. In each group follow the policy in Section~3, and in each
tail always take an advertiser of largest remaining budget. The policy
uses only current and past eligibility and budgets. In particular it
does not require the partition in advance.

Until fresh advertisers are exhausted, the nonfresh fraction has
predictable increments $1/s$, plus the centered deletion errors from
Lemma~\ref{lem:tail}. The sum of their squared bounds is $O(1/M)$.
By the maximal inequality, the nonfresh fraction follows the partial
harmonic sums up to $o_{\Prob}(1)$, uniformly until exhaustion or the
end of the prefix. Since $H\le h<1$, exhaustion has probability $o(1)$.
Thus the expected prefix revenue divided by $N$ tends to
$(1-\alpha)(1-a)$ and the nonfresh fraction tends to $h$ in probability.
All nonfresh members have budget $a$ under this policy.

A uniform random ordering followed by consecutive groups of size $m$
implements the partition. Conditional on the counts at the end of
the prefix, the types in any fixed number of positions form a sample
without replacement. For $k$ fixed positions, coupling with draws
with replacement fails with probability at most $\binom{k}{2}/M$.
Thus the types in one group tend in law to the independent reference
types. Two distinct groups jointly tend to independent copies.
The policy may break ties by independent uniform choices within
each group. With independent
subset draws and deletions the same joint convergence holds for group
payments and counts of surviving levels. Each variable is bounded for
fixed $m$, so the variance of its group average tends to zero by the
two-group covariance formula.

It follows that pair revenue per group tends to $B_*$ and the two
empirical profiles tend to \eqref{eq:profiles}. By the attainment
part of Lemma~\ref{lem:tail}, expected revenue divided by $N$ tends to
\[
 (1-\alpha)(1-a)+\alpha B_*/m+
 \alpha\sum_{i=U,V}u_i\int_0^1(1-e^{-Q_i(t)})\dd t
 =\omega\rho .
\]
This completes the proof of Theorem~\ref{th:value}.

\section{Parameters and numerical bounds}\label{sec:params}

For fixed $m,b,\alpha$ the prices in \eqref{eq:profiles} depend on the
interval index alone. Write $p_{ij}$ for the price in interval $j$
of pool $i$. Since $x\le y$, expansion of \eqref{eq:gains} gives
\begin{align*}
 d_2&=y(1-\lambda p_{V3})-a(1-\lambda p_{V1}),\\
 d_3&=x(1-u p_{U3}-w p_{V2})-a(1-u p_{U1}-w p_{V2}).
\end{align*}
Both are affine in $x,a$. This gives a way to select bids.
For the first row below, the intersection $d_2=d_3=0$ is near
$(x,a)=(0.460892,0.3146855)$. We choose nearby rational values
on the feasible side. The other rows keep the two bids equal.

\begin{center}
\begin{tabular}{@{}crrccccc@{}}
\toprule
 & $m$ & $b$ & $\alpha$ & $x$ & $a$ & $\omega$ & interval for $\rho$\\
\midrule
I &25&9&.594&.46089&.31468&.87223992&$(.63137291,.63137293)$\\
II&26&8&.609&.5&.30&.8827&$(.63145911,.63145913)$\\
III&27&8&.546&.5&.25&.8865&$(.63150500,.63150502)$\\
\bottomrule
\end{tabular}
\end{center}

The following bounds use the same rows. All input decimals are exact.
\begin{center}
\begin{tabular}{@{}cccccc@{}}
\toprule
 & lower $d_1$ & lower $d_2$ & lower $d_3$ & upper $\eta$ & upper $K$\\
\midrule
I & .054 & .00000425 & .00000243 & .00000001 & 1.04\\
II& .080 & .00106 & .02530 & .000003 & 1.04\\
III& .080 & .00042 & .02338 & .000004 & .98\\
\bottomrule
\end{tabular}
\end{center}

Here are details for obtaining the displayed intervals with rational
arithmetic. Put $z=(1-\alpha)/(1+\alpha)$. For $h$ use the bounds
\[
 L=2\sum_{j=0}^{12}\frac{z^{2j+1}}{2j+1}
 \le h\le L+\frac{2z^{27}}{27(1-z^2)} .
\]
They follow by summing the remaining geometric majorant.
The lower endpoints for $h$ rounded down to ten decimal places are
$.5208759596$, $.4959370112$ and $.6051363032$, respectively,
and adding $10^{-10}$ gives upper endpoints. Substitute these intervals
in \eqref{eq:profiles}. For each resulting $Q\in[l,r]\subset[0,1]$ use
\[
 \sum_{j=0}^{15}\frac{(-r)^j}{j!}\ \le\ e^{-Q}\ \le\
 \sum_{j=0}^{16}\frac{(-l)^j}{j!}.
\]
For example, row I gives, to within $10^{-8}$ in each coordinate,
\begin{align*}
 (p_{U1},p_{U2},p_{U3})&=(.3678794424,.6193256585,.6446008160),\\
 (p_{V1},p_{V2},p_{V3})&=(.3830129773,.6446008160,.6918912269).
\end{align*}
Using the unrounded bounds, multiply by the three interval lengths
for each pool and sum to obtain $W_i(1)$. Then use
$P(a)=a(up_{U1}+wp_{V1})$, \eqref{eq:slacks}, \eqref{eq:rho}
and \eqref{eq:finite}. For row I one obtains
$.541273070<P(1)<.541273074$.

\begin{proof}[Proof of Theorem~\ref{th:main}]
All three rows satisfy \eqref{eq:cond}. Each distribution has
constant offline value. For any randomized algorithm there is an input
in the support with expected ratio at most the distributional average,
which is at most $R_N$. Take arbitrarily large admissible $N$ in
Theorem~\ref{th:value} and apply rows I and III. The same argument
allows an additive constant in the competitive guarantee, since
$\OPT=N\omega$ diverges. Row II additionally gives a ratio below
$0.63146$ for bids in $\{1/2,7/10,1\}$.
\end{proof}

For the finite statement take row I with $N=12{,}500$. Then $M=7425$
and there are $297$ groups. The finite bound gives
\[
 R_N < .63137293+\frac{1.04}{12{,}500\cdot .87223992}<.63147.
\]

\section{How large should the hidden subset be?}

The subset size controls two competing effects. A larger subset makes
the first payment easier to complete. A smaller subset concentrates
the deletion risk faced by the second recipient. We can separate the
two effects in the value formula.

\begin{corollary}\label{cor:size}
Fix $a,x,\alpha$ satisfying the assumptions of Section~2,
$0<h<1$, and
\[
 x\big(1-1/(e\alpha)\big)>a(1-1/e).
\]
Let $m\to\infty$ with $b=b(m)\to\infty$ and $b<m$, taking the
limit in $N$ first. Write $c=a(1-\alpha)>0$.
Then \eqref{eq:cond} holds eventually, and
\begin{equation}\label{eq:size}
 e\omega m\,(1-1/e-\rho)
 =c-\frac{cb}{m}-\frac{y}{2b}
   +O\big(m^{-1}+b^{-2}\big).
\end{equation}
Among these growing subset sizes the smallest loss from $c$ to first
order is $\sqrt{2cy/m}$. It is attained when
$b\sim\sqrt{ym/(2c)}$.
\end{corollary}

\begin{proof}
Put $p=1/(e\alpha)$. Both second and third prices of either pool
tend to $p$, and the first prices tend to $1/e$. Consequently
$d_1\to (1-a)(1-p)-a(1-1/e)$ and
$d_2\to y(1-p)-a(1-1/e)$. The formula for $d_3$ in Section~7
gives $\liminf d_3\ge x(1-p)-a(1-1/e)$, since $p>1/e$.
These bounds are positive while $\eta\to0$.

Let $\widetilde\rho$ denote \eqref{eq:rho} with the terms $h^m,h^b$
replaced by zero everywhere, retaining $h$ itself.
By \eqref{eq:profiles} the changes in the two profiles are bounded
by $h^m/m$ and $h^b/b$, respectively. Exponentiation with a minus
sign is one-Lipschitz on nonnegative arguments. Since $w\le b/m$,
$m|\rho-\widetilde\rho|=O(h^b)$.
With $r_j=e^{1/j}$ the simplified expression reads
\[
 e\omega(1-\widetilde\rho)
 =u\big(\omega+x(r_m-1)\big)
  +w\big(\omega r_m+y(r_b-r_m)\big).
\]
Set $L_j=1-(j-1)(r_j-1)$. Substituting $\omega=1-c$ and $x+y=1$
and collecting terms gives
\[
 e\omega m\,(1-1/e-\widetilde\rho)
 =c\big(1-(b-1)(r_m-1)\big)-xL_m-yL_b .
\]
Now $L_j=1/(2j)+O(j^{-2})$ and $(b-1)(r_m-1)=b/m+O(1/m)$
uniformly for $b<m$. This proves \eqref{eq:size}. The remainder
is $o(b/m+1/b)$. Apply the arithmetic-geometric mean inequality to
$cb/m+y/(2b)$ and round the balancing choice to an integer.
\end{proof}

\paragraph{Scope.}
The matching online policy is tailored to the input distribution.
The analysis does not determine the competitive ratio of the general
problem or prove optimality within all choices of group sizes and bids.
A natural next question is whether more than two nested offers in a
group can lower the bound while retaining a tractable limiting policy.

\medskip
\noindent\textit{Preparation note.}
This manuscript and the proposed proofs were generated by an OpenAI
model. They have not undergone independent human peer review.

\end{document}